\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{researchdesk}
\newcommand{\RDTableHead}{\rowcolor{RDTable}}
\ifPDFTeX\else\IfFontExistsTF{Menlo}{\setmonofont[Scale=.85]{Menlo}}{}\fi
\usepackage[unicode]{hyperref}
\ifPDFTeX\else
\DeclareFontShape{OMS}{cmsy}{m}{n}{<->cmsy10}{}
\DeclareFontShape{OML}{cmm}{m}{it}{<-9>cmmi8<9->cmmi10}{}
\fi
\title{Zarankiewicz numbers on sixteen rows\\for every width from 133}
\author{Kenny Choi}
\date{4 January 2027}
\RDBylineNote{\href{https://orcid.org/0009-0005-0184-8323}{ORCID 0009-0005-0184-8323}}
\RDKind{Preprint}
\RDVersion{v1.0}
\RDShortTitle{Zarankiewicz numbers on sixteen rows}
\hypersetup{pdftitle={Zarankiewicz numbers on sixteen rows for every width from 133},pdfauthor={Kenny Choi},pdfsubject={Exact values and adjacent bounds for the all-one 3 by 3 submatrix problem}}
\newcommand{\Z}{Z}
\newcommand{\C}[2]{\tbinom{#1}{#2}}
\newcommand{\src}[1]{\texttt{#1}}
\newcommand{\sums}{\sum_{i<j}}
\begin{document}
\maketitle
\begin{abstract}
How many ones fit in a binary matrix with sixteen rows and $n$ columns if no three rows and three columns form an all-one square?
We determine the maximum for every width $n\ge133$. A single construction covers widths 134 through 280. We delete a point of an inversive plane, double the resulting blocks and replace selected pairs of copies. At 133 the construction gives 628 ones. To exclude 629, we show that five rows would need more missing triples than the entire matrix can afford. The theorem has a Lean proof with no search hypothesis. We also give bounds for $114\le n\le132$, separating four computer-assisted improvements from the unconditional bounds.
\end{abstract}

\section{The exact range}
Write $\Z(n)=z(16,n;3,3)$ for the maximum above. Rows and columns of a forbidden square must have \emph{distinct indices}. Columns with the same support are legal. Equivalently, use $n$ subsets of a sixteen-point set, counting repetitions, so that each triple of points occurs at most twice. The weight $E$ is the sum of their sizes. The least weight forcing a square is $\Z(n)+1$.

\textbf{Theorem 1.} For every integer $n\ge133$,
\[
\boxed{\displaystyle
\Z(n)=
\begin{cases}
628 & n=133,\\
640+10q-4r &134\le n<280,\\
\lfloor(1120+8n)/3\rfloor &280\le n<1120,\\
1120+2n &1120\le n,
\end{cases}}
\]
where in the second line $q=\lfloor(n-134)/3\rfloor$ and $r=136+3q-n\in\{0,1,2\}$.

Guy's theorem gives the third line \cite[Thm.~8 and Table~1]{guy}, and Čulík's theorem gives the fourth \cite[p.~165]{culik}. In the second line we attain Roman's counting bound \cite[Thm.~1]{roman} or its one-unit correction due to Sadhu \cite[Cor.~1.1(1)]{sadhu}. The separate issue at 133 is that both counting by triples and counting by pairs still allow 629.

The three-step pattern can be seen in the first few values.
\begin{RDTable}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{lrrrrrrr}
\RDTableHead
Width $n$ &133&134&135&136&137&138&139\\\hline
$\Z(n)$ &628&632&636&640&642&646&650\\\hline
\end{tabular}
\end{RDTable}
In the construction at 136 every triple occurs twice. Two identical columns of size five can then be replaced by five columns of size four without changing a single triple count. This adds three columns and ten ones. Removing one or two of the original fours fills the intervening widths.

At width 132 we obtain $624\le\Z(132)\le625$. Thus 133 marks the start of the uninterrupted exact range proved here. Table~\ref{tab:near} gives every preceding width down to 114. In particular $\Z(115)=565$ and $\Z(125)=600$ without any computational exclusion. The proof of Theorem~1 occupies Sections~\ref{sec:charges}--\ref{sec:boundary} and is independent of the table.

\newpage
\section{Two upper bounds and their slack}\label{sec:charges}
Call a column of size $j$ a $j$-set, or simply a four, a five or a six when $j=4,5,6$. A sum over columns, with size denoted by $c$, counts each position once. There are $\C{16}3=560$ triples. In the \emph{leave} put $2-b$ copies of a triple that occurs in $b$ columns. Its total size is
\[
 L=1120-\sum_{\rm columns}\C c3 .
\]
A five uses ten units of this budget. Two copies of a five use all twenty units on its own ten triples.

\subsection{Counting triples}
The successive differences of $\C c3$ are $\C c2$ and are nondecreasing. The line through the values at $k,k+1$ therefore lies below the sequence on integers. Summing it gives Roman's inequalities \cite[Thm.~1, (7)]{roman}, in particular
\begin{equation}\label{eq:rom}
 6E\le1120+20n,\qquad 3E\le1120+8n,\qquad E\le1120+2n
\end{equation}
for $k=4,3,2$ respectively. In the first inequality the slack is $L$ plus the sum of
$g(c)=\C c3+20-6c$. In particular $g(4)=g(5)=0$, $g(3)=3$, $g(6)=4$ and $g(c)\ge8$ otherwise.

\subsection{Counting through a pair}
Fix a pair of rows. The sum of $c-2$ over common columns counts the possible third rows with multiplicity, so it is at most $2\cdot14=28$. Charge the pair
\[
 \rho(c)=\max\{0,\lfloor 2(c-2)/3\rfloor\}
\]
in each such column. The rounding takes place before summing. Its total charge is an integer at most $\lfloor56/3\rfloor=18$. Let $a_{ij}$ be the difference from 18 at pair $\{i,j\}$ and put $D=\sums a_{ij}$. Since $18\C{16}2=2160$, the following is an identity.
\begin{align}
 S:=70n+3280-20E
   &=L+D+\sum_{\rm columns}\phi(c),\label{eq:slack}\\
 \phi(c)&=70+\C c3+\rho(c)\C c2-20c.\notag
\end{align}
At $c=0,\ldots,7$ the costs are $70,50,30,11,0,0,0,28$. They increase thereafter since the triple term alone increases by at least 21 per step and the pair term is nondecreasing.

Thus $E\le7n/2+164$, the $k=5$ instance of Davies, Gill and Horsley \cite[Thm.~1.3]{dgh} with $\alpha=1$ and $\beta=1/4$. The usefulness of \eqref{eq:slack} is that it splits the loss into uncovered triples, unused pair charges and individual column costs. Whenever $S\le10$ every column has size 4, 5 or 6. The same conclusion holds for $S\le20$ if every column has size at least 4.

\subsection{Where to change the construction}
Solving $(1120+20n)/6=7n/2+164$ gives $n=136$. At this width equality in both bounds requires a list of fours and fives covering every triple twice. If there are $P$ fives, the triple count becomes $4(136-P)+10P=1120$, so we need exactly 96. The next change comes at 280, where the first two bounds in \eqref{eq:rom} meet. There the target is a double cover entirely by fours. The replacement in Section~1 connects these two requirements.

\newpage
\section{From an inversive plane to the full range above 133}
\subsection{A design at the intersection of the bounds}
Roman \cite[p.~192]{roman} uses inversive planes for equality with triple multiplicity one on $q^2+1$ points. We use the order-four plane on seventeen points, shortening some blocks before doubling. For the classical family see \cite[§2]{inv}. Here is the construction.

On the projective line $\mathrm{F}_{16}\cup\{\infty\}$ take the distinct images of the subline over $\mathrm{F}_4$ under fractional linear transformations. The subfield consists of the four roots of $x^4=x$, since the nonzero elements of $\mathrm{F}_{16}$ form a cyclic group of order 15. Over either field, a unique fractional linear map sends any ordered triple of distinct points to $(\infty,0,1)$. For finite $a,b,c$ it is
\[
 x\longmapsto \frac{(x-b)(c-a)}{(x-a)(c-b)}.
\]
If one point is infinite, omit the two factors involving that point. Uniqueness follows because a map fixing $\infty,0,1$ is the identity. For any ordered triple in the large line, apply the inverse map to the subline. This gives the unique block containing the triple, since any other parametrization can first move its three preimages to the standard triple within the subline.

There are $\C{17}3/\C53=68$ blocks and $\C{16}2/\C42=20$ through any point. Delete one point, \emph{retaining} the twenty shortened blocks. This gives a $3$-wise balanced design with block sizes 4 and 5, in the class studied by Kramer and Mathon \cite{km}. Each remaining triple occurs once. Doubling gives 40 fours and 96 fives, of weight $160+480=640$. Denote this list by $T$.

\subsection{A replacement with no loss of coverage}
Replace both copies of a five by all five of its four-subsets. Each triple in it lies in exactly two of the new columns. The width rises by three and the weight by ten. Make $q$ such replacements on distinct original fives, then discard $r$ of the original fours. This gives
\[
 (n,E)=(136+3q-r,\ 640+10q-4r),\qquad 0\le q\le48,\quad 0\le r\le2 .
\]
For example the first replacement gives weight 650 at width 139. Removing one or two original fours now gives 646 at 138 and 642 at 137.

The slack in $6E\le1120+20n$ is $4r$. For $r=0,1$ this proves optimality. For $r=2$ a gain of one would leave slack two. All columns would be fours and fives by $g$, with $L=2$. At each point the leave degree is $210=2\C{15}2$ minus a sum of threes and sixes. A positive multiple of three is impossible in a leave of size two. This proves the required correction directly.

Sadhu \cite[Cor.~1.1(1) and §7.1]{sadhu} gives this correction and both endpoint cases. At 278 the value is 1112. At 279 deleting a four from the design at 280 leaves 1116 ones, meeting the rounded triple bound.

\subsection{The classical ranges}
At $q=48,r=0$ the 280 fours form a $3$-$(16,4,2)$ design. Guy \cite[pp.~9, 15]{guy} gives the maximum double packing size $T_{2,16}=280$ and the forcing number $1+3n+\lfloor(1120-n)/3\rfloor$ from $1120-3T_{2,16}=280$ through 1120. We give the construction to keep the transition explicit.

Write $n-280=3j+s$ with $0\le s\le2$. Replace $j$ fours by their four triples each, gaining $8j$ ones. For $s=1$ append a pair. For $s=2$ replace one further four by three of its triples, gaining five ones. This attains the second bound of \eqref{eq:rom} after rounding down. At 1120 each triple occurs twice as a column. Arbitrary pairs now attain the third bound forever, as in Čulík's theorem \cite{culik} after interchanging zero and one and subtracting one from the forcing number.

\newpage
\section{Why 629 ones fail at width 133}\label{sec:boundary}
Deleting three fours from $T$ gives 628. If more were possible, turning some ones to zeros would give exactly 629. Then $S=10$ and $1120+20n-6E=6$. Thus sizes are 4, 5, 6 and at most one six occurs. A six would leave 37 fours and 95 fives. At a point incident with $q_i,p_i,h_i$ fours, fives and sixes, respectively,
\[
 3q_i+6p_i+10h_i\le210.
\]
Since $h_i\le1$, division by three and integrality give $q_i+2p_i+4h_i\le70$. Summing gives $148+950+24\le1120$, a contradiction.

We have 36 fours and 97 fives. Put $e_i=70-q_i-2p_i\ge0$, so $\sum e_i=6$. Mark the points with $e_i>0$. For each pair, let $x_{ij},w_{ij}$ count its fours and fives. Its leave multiplicity satisfies
\[
 \ell_{ij}=28-2x_{ij}-3w_{ij}\ge0,\qquad
 \sum_{j\ne i}\ell_{ij}=6e_i,\qquad \sum_{j\ne i}w_{ij}=4p_i.
\]
In particular $w_{ij}\le9$. Equality forces $\ell_{ij}=1$ and two marked ends. At an unmarked end $w_{ij}$ is even since $\ell_{ij}=0$.

A marked point has at most five marked partners, so $4p_i\le125$ and $p_i\le31$. An unmarked point has $4p_i\le120$ and $p_i\le30$. If $w_{ij}\le7$, the bounds on $p_i$ and $p_j$ both drop by at least one. Indeed at a marked end the sum loses at least two from 125, since an unmarked partner forces $w_{ij}\le6$. At an unmarked end it falls below 120. But the total room for losses is at most one, since
\[
 16\cdot30+\#\{i:e_i>0\}\le486,\qquad \sum_i p_i=5\cdot97=485 .
\]
Hence every $w_{ij}$ is 8 or 9.

\textbf{The five points that force a contradiction.} Each point has $p_i=30$ or 31. Exactly five have 31. In the graph of pairs with $w_{ij}=9$ the degree of point $i$ is $4p_i-120$. It equals four at these five points and zero elsewhere. These five points therefore form a clique. Each needs at least six incident leave units, of which exactly four are internal. At least ten units cross to the other points. Thus
\[
 36=\sum_i 6e_i=\sum_i\sum_{j\ne i}\ell_{ij}\ \ge\ 5\cdot6+10=40.
\]
This contradiction proves the last outstanding case of Theorem~1. \hfill$\square$

\section{What the transition says about earlier bounds}\label{sec:comparison}
Roman's line through sizes 4 and 5 is sharp at $136,139,\ldots,280$. Moving one step to the left of any of these widths costs four ones and still attains the rounded line. Two steps to the left, divisibility costs one more unit relative to that line. Moving three steps left of 136 is different. At 133 the triple and pair ceilings are 630 and 629, and Section~\ref{sec:boundary} excludes the latter.

Consider the conjecture in \emph{version 2} of Sadhu's manuscript \cite[Conj.~9.1]{sadhu}. In that notation $m=16$, $s=t=3$, $T=280$ and $c=280-n$. Theorem~A there gives $\mathrm{Rom}=4n+\lfloor 2c/3\rfloor$ for $1\le c\le168$. For $c=2,5,\ldots,167$ Corollary~1.1(1) gives $\Z(n)\le\mathrm{Rom}-1$ and already gives equality at $n=278$. The parameters satisfy the hypotheses for the proposed equality. In particular $16\not\equiv3\pmod4$, and the construction at 280 gives the required design with block multiplicities allowed. Design existence at this order is also recorded in \cite[p.~3]{sadhu}. In Theorem~B there, $d=3$, $\mu=210\bmod3=0$, $\sigma=2$ and $16\mu\ne3\sigma$.

Theorem~1 gives equality at all 49 selected widths $134,137,\ldots,278$. Section~\ref{sec:seven} returns to the other seven widths, where the proposed equality fails.

\newpage
\section{The nineteen widths immediately below 133}\label{sec:table}
\textbf{Theorem 2.} For $114\le n\le132$, the entries below satisfy
\[
 W\le \Z(n)\le U=\left\lfloor(7n+326)/2\right\rfloor .
\]
Both inequalities have Lean proofs without an enumeration hypothesis. In particular $\Z(115)=565$ and $\Z(125)=600$.

\textbf{Computer-assisted bounds.} Each number in $U_{\rm comp}$ uses a separate finite exclusion in Section~\ref{sec:finite}. Dashes mean that we retain $U$. These calculations give equality at 114, 116 and 118. At 120 they still leave two possible values.

\refstepcounter{table}\label{tab:near}
\textbf{Table \thetable.} Attained weight, two levels of upper bound and witness. The last three columns count all positions, including copies. Section~\ref{sec:orbits} gives the lists $A_j,B_j$ and Section~3 gives $T$.
\begin{RDTable}
\setlength{\tabcolsep}{9pt}
\begin{tabular}{rrrrcrrr}
\RDTableHead
$n$&$W$&$U$&$U_{\rm comp}$&Family&Fives&Fours&Triples\\\hline
114&561&562&561&$A_0$&105&9&0\\
115&565&565&--&$A_0$&105&10&0\\
116&568&569&568&$A_0$&105&10&1\\
117&571&572&--&$A_0$&105&10&2\\
118&575&576&575&$A_1$&103&15&0\\
119&578&579&--&$A_1$&103&15&1\\
120&581&583&582&$A_1$&103&15&2\\
121&585&586&--&$A_2$&101&20&0\\
122&588&590&--&$A_2$&101&20&1\\\hline
123&592&593&--&$B_0$&100&23&0\\
124&596&597&--&$B_0$&100&24&0\\
125&600&600&--&$B_0$&100&25&0\\
126&603&604&--&$B_0$&100&25&1\\
127&606&607&--&$B_0$&100&25&2\\
128&610&611&--&$B_1$&98&30&0\\
129&613&614&--&$B_1$&98&30&1\\\hline
130&616&618&--&$T$&96&34&0\\
131&620&621&--&$T$&96&35&0\\
132&624&625&--&$T$&96&36&0\\\hline
\end{tabular}
\end{RDTable}
With the four improvements there are five exact values, twelve gaps of one and two gaps of two, at 122 and 130. In particular the upper endpoint 590 at 122 remains open. At the right edge a 625 at 132 would imply a 621 at 131 by deleting a column of size at most four (the mean is below five) and thinning if necessary. Equivalently, excluding 621 at 131 would settle both widths at their lower endpoints. A 621 construction alone would leave width 132 undecided.

\newpage
\section{Two small orbit constructions}\label{sec:orbits}
Retaining the 96 fives of $T$ and enough fours gives $4n+96$ ones for $96\le n\le136$. For instance this gives 556 at 115 and 596 at 125. To reach 565 and 600 we give up full triple coverage and keep more fives. Two lists suffice for every improvement over this baseline in Table~\ref{tab:near}.

Label the points $a+5j$, with $a\in\mathrm{Z}/5$ represented by $0,\ldots,4$ and $j=0,1,2$, and one extra point 15. Fix 15. Apply the twenty maps
\[
 (a,j)\longmapsto (2^u a+t,\ \tau^u(j)),\qquad
 0\le u<4,\quad t\in\mathrm{Z}/5,\quad \tau=(0\ 1).
\]
Encode a set $X$ by $\sum_{i\in X}2^i$. For each seed separately take its \emph{distinct} images and then apply the indicated multiplicity. For example, seed 31 gives the two images 31 and 992, each taken twice. Leave entries give the triples still available, each with multiplicity one.

\begin{RDTable}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{lp{.335\linewidth}p{.335\linewidth}}
\RDTableHead
Orbit & $A_0$ & $B_0$\\\hline
Fives, twice &31&31\\
Fives, once &1204, 1420, 3176, 3331, 3720, 7173, 31744, 32884, 32952, 35860, 36480&
1126, 1420, 3176, 3331, 3348, 7328, 31744, 32884, 35860, 36480\\
Fours, twice &33825&33825\\
Fours, once &none&184, 32812\\
Leave &50, 1036, 3328&1042, 3080\\\hline
\end{tabular}
\end{RDTable}

\subsection*{Checking the lists}
Start 560 counters at zero. For each seed form the set of masks obtained by moving every one-bit under the twenty maps. For each resulting mask add its prescribed multiplicity to every counter indexed by three of its bits. Including the leave row gives 560 twos for each family. The respective counts of fives, fours and leave triples are $(105,10,30)$ and $(100,25,20)$. The total triple counts, including the leave, are
\[
 \begin{array}{rl}
 A_0&\quad105\cdot10+10\cdot4+30=1120,\\
 B_0&\quad100\cdot10+25\cdot4+20=1120 .
 \end{array}
\]
The total alone could hide excess on one triple offset by a deficit on another. The script \src{check.py} performs these loops and compares the orbits with the lists used in the proofs.

\subsection*{Reading a row of the table}
In $A_j$ or $B_j$ replace the two copies of each of the first $j$ masks in $(31,992)$ by its five four-subsets as in Section~3. This preserves the leave. Take the indicated numbers of fours and fives and append the indicated number of distinct leave triples from the original family. Deletions can only free capacity. Thus every row in Table~\ref{tab:near} has the advertised witness. At 122, for example, the two replacements in $A_2$ give 101 fives and 20 fours, and one available triple raises the weight to $505+80+3=588$. This gains four over the $4n+96$ construction. No upper bound assumes symmetry.

\newpage
\section{What near equality forces at a point}\label{sec:local}
Assume all columns have sizes 4, 5, 6 and denote their numbers by $Q,P,m$, respectively. For a pair write $x,w,y$ for its numbers of fours, fives and sixes, and $\ell$ for its multiplicity in the leave. The equations $x+2w+2y=18-a$ and $2x+3w+4y=28-\ell$ give
\begin{equation}\label{eq:pair}
 w=8-2a+\ell,\qquad x+2y+2\ell=2+3a .
\end{equation}
At a point let $q,p,h$ count its fours, fives and sixes, let $f$ be its leave degree and let $d$ be the sum of incident pair deficits $a$. The sum of incident $\ell$ is $2f$. Summing $w$ and counting triples through the point yield $4p=120-2d+2f$ and $3q+6p+10h+f=210$. Hence
\begin{equation}\label{eq:local}
 2p=60+f-d,\quad 3q=30+3d-10h-4f,\quad
 h+f\equiv0\pmod3,\quad d\equiv f\pmod2.
\end{equation}
Call a point \emph{active} if $h+f>0$. The $k$ active points support every six and every leave triple. Since $\sum h=6m$, $\sum f=3L$ and $\sum d=2D$,
\begin{equation}\label{eq:k}
 k\le2m+L,\qquad 5h+2f\le k-1+\lfloor3d/2\rfloor\quad\text{at an active point}.
\end{equation}
The second inequality sums $y+\ell$ from \eqref{eq:pair} over active partners.

\textbf{Equality in the pair bound.} If $S=0$, then $L=D=0$. Thus $w=8$, $x+2y=2$, $p=30$ and $3q+10h=30$. Each $h$ is 0 or 3, so $m\le8$. A six would meet twelve other sixes, two at each point, all distinct since $y\le1$. Consequently $m=0$, $Q=40$, $P=96$ and $n=136$. This proves Theorem~2's upper bound at all even widths by integrality.

\textbf{The remaining slack.} At an odd width a violation of Theorem~2's upper bound must have $S=10$. Then \eqref{eq:slack} gives $L+D=10$. Subtracting four per column gives $P=E-4n-2m$. Substituting in the triple count gives
\begin{equation}\label{eq:near}
 L=139-n-4m,\qquad 2P=188+L,\qquad 2Q=90-3L-10m .
\end{equation}

We shall use $h\le1+d$ with one possible exception, $(h,f,d)=(3,0,0)$. Indeed $h=2,d=0$ requires even $f\le2$ congruent to 1 modulo 3. For $h=3,d\le1$, \eqref{eq:local} forces $f=d=0$, and for $h\ge4$ use $3d\ge10h-30$. An exceptional point meets all fifteen partners on sixes exactly once by \eqref{eq:pair}. It forces $k=16$.

\section{Two exact intermediate widths}\label{sec:two}
\subsection{The lower end and width 115}
We include the auxiliary width 113 because deleting a small column at 114 leads to it. At 113 a weight of 559 gives $S=10$ and $m=4,5,6$. Here $D=4m-16$. For $m\le5$ there are at most two exceptional points. Three would need at least $9-3=6$ sixes, since each pair of exceptional points shares at most one six. Hence $6m\le16+2D+4=8m-12$, impossible. At $m=6$ we have $k\le14$ and no exception, giving $36\le16+16$, again impossible. Thus $\Z(113)\le558$.

A weight of 566 at 115 gives $S=10$. The triples $(m,L,D)$ are $(4,8,2),(5,4,6),(6,0,10)$. For $m=5,6$ we have $k\le14,12$ respectively. Without exceptions we may sum $h\le1+d$ over active points to get $6m\le k+2D$, impossible in both cases. For $m=4$ there is at most one exception because two sets of three sixes out of four overlap at least twice. Then $24\le16+4+2$, also impossible. This proves $\Z(115)=565$.

\newpage
\subsection{Width 125}
At weight 601, $S=10$ and the triples $(m,L,D)$ are $(1,10,0),(2,6,4),(3,2,8)$. For $m=3$, $k\le8$ and summing \eqref{eq:pair} on active pairs gives $51=15m+3L\le\C82+3D/2=40$. For $m=1$, every $d=0$. By \eqref{eq:local} we have $f=2$ on the six and $f=0$ or 6 off it. Then $\sum f=30$ gives $k=9$. On the six \eqref{eq:k} requires $9\le8$.

For $m=2$ let the two sixes meet in $t$ points. Common points require $f\ge1$, exclusive points $f\ge2$. Hence $18=\sum f\ge24-3t$. Each common pair has $y=2$, costing at least one $a$, so $\C t2\le4$. Thus $t=2$ or 3.

\textbf{If $t=3$,} one point has three extra leave incidences. Each common point needs $d\ge2$ and, at its minimum $f=1$, needs $d\ge3$ by parity. Since $\sum d=8$, the extra incidences go to a common point. The three $d$ values exhaust the budget. A leave triple through a common point cannot use an exclusive point, since their pair has $y=1,a=0$. Points outside the union have $f=0$. Thus all such triples use exactly the common points, incompatible with degrees $4,1,1$.

\textbf{If $t=2$,} all $f$ are minimal and $k=10$. Each common point needs $d\ge3$ by \eqref{eq:k} and parity. At most one other point has positive $d$, since the others have even $d$. Both partners in a leave triple through a common point must have positive $d$, as each shares a six with it. Hence one leave triple uses both common points and an exclusive point. Its pairs cost at least $2,1,1$ units of $a$, exhausting $D$. Any further leave triple uses three exclusive points. Two share a six and would need a further unit. This proves $\Z(125)=600$.

\section{The other odd widths}\label{sec:odd}

Write $r=16-k$ for the number of inactive points. Let $V$ be twice the sum of $a$ on inactive pairs and $C$ the sum across the two classes. For a four let $z$ count its inactive points. From \eqref{eq:local} and \eqref{eq:pair},
\[
 \sum z=10r+V+C,\qquad \sum z(z-1)=2r(r-1)+3V.
\]
Put $G=\sum(z-2)(z-3)\ge0$, using integrality. Expanding yields
\begin{equation}\label{eq:moment}
 G+V+4C=2r^2+6Q-42r=:J .
\end{equation}
For an active point $i$, any four through it contributes at least $4-2z$ to $G$, since $(z-1)(z-2)\ge0$. Over such fours $\sum z\le2r+3C$ by \eqref{eq:pair}. Consequently
\begin{equation}\label{eq:cost}
 4q_i\le G+4r+6C .
\end{equation}

For $n=117,119,121,123,127,129,131$ try $m=0,\ldots,5$ and $r=0,\ldots,13$. These ranges follow from \eqref{eq:near}, since either a six or a leave triple occurs. Retain precisely $0\le L=139-n-4m\le10$, $r\le10$ if $m>0$, $16-r\le2m+L$, and $42r+9L+30m\le2r^2+270$ from \eqref{eq:moment}. The complete substitution gives
\begin{RDTable}
\setlength{\tabcolsep}{12pt}
\begin{tabular}{clcl}
\RDTableHead
$n$ & $(m,L,r)$ & $n$ & $(m,L,r)$\\\hline
117 & $(3,10,0\text{--}2),\ (4,6,2)$ & 123 & $(2,8,4)$\\
119 & $(3,8,2\text{--}3)$ &127, 131 & none\\
121 & $(2,10,2\text{--}3)$ &129 & $(0,10,6)$\\\hline
\end{tabular}
\end{RDTable}

When $L=10$ all $d=0$. At $m=0$ each active point has $f\ge6$, so $k\le5$, contradicting $r=6$. At $m=2,3$ the only positive $h$ are 1 and possibly 3. A point with $h=1$ has $f=2,q=4$. Two such points on a common six share no four by \eqref{eq:pair}. Thus at most $\lfloor Q/4\rfloor$ such points fit on each six. At $m=2$ this allows only five per six. At $m=3$ it allows three, and at most one exceptional point can belong to all three. Neither fills a six.

\newpage
At 117 with four sixes, $r=2$ rules out exceptions, giving $24\le k+2D=22$. At 123 with $r=4$ and 119 with $r=3$, we have $J=2,0$ respectively. Thus $C=0$ and \eqref{eq:cost} gives $q_i\le r$ at active points. Summing gives $4Q\le10r+J+kr$, or $92\le90$ and $72\le69$ respectively.

\subsection{The last possibility at 119}
Here $m=3,L=8,D=2,r=2$, so $Q=18$ and $P=98$. There is no exception. Equality in $6m\le k+2D=18$ forces $h=1+d$ at each active point and $d=0$ at the two inactive points. Substitution in \eqref{eq:local} leaves only
\[
 (h,f,d)=(1,2,0),\ (2,1,1),\ (3,0,2)
\]
on the active points. Consider a leave triple. All three points have $d\le1$, and on each of its pairs $y\le a$ by \eqref{eq:pair} since $\ell\ge1$ and $a\le1$. Counting the union of their incident six positions gives, within this triple,
\[
 3+\sum d=\sum h\le 3+\sum y\le3+\sum a\le3+\tfrac12\sum d .
\]
Thus every point of a leave triple has $d=0$, excluding type $(2,1,1)$ since it has $f=1$. There are two points of type $(3,0,2)$, forming a set $C_0$, twelve of type $(1,2,0)$, and two inactive points $O$. Each six $S$ consists of $C_0$ and a group $B_S$ of four. These three groups are disjoint.

Let $U=C_0\cup O$. The pair $C_0$ has $y=3$ and spends both units of $D$. By \eqref{eq:pair} it occurs in two fours and four fives. Each point of $C_0$ has $q=2$ and shares two fours with each point of $O$. Both fours must therefore be $U$. Every five meets $U$ in at most two points.

For one five, write $a,b$ for its counts in $C_0,O$, and $v=a+b$. Write $b_S,u_S$ for its counts in $B_S,S$, so $u_S=a+b_S$. We use the elementary inequality
\begin{equation}\label{eq:119}
 \sum_S\left(u_S+2\C{u_S}3+2\C{b_S}3-2\C{u_S}2\right)
       +2a+b+2\C a2\ \ge\ 1+2\C v2 .
\end{equation}
For a direct check take $a=0,1,2$, $b=0,\ldots,2-a$, and the first two group counts from 0 through 4. Set the third to $5-v$ minus the first two and skip it if outside $[0,4]$. All 78 ordered patterns satisfy \eqref{eq:119}.

Sum over all 98 fives. At points of $C_0,O,B_S$ the five degrees are $29,30,31$ respectively. Thus for each $S$ the sum of $u_S$ is $2\cdot29+4\cdot31=182$. A triple within $S$ has at most one remaining use. The sums of $\C{u_S}3$ and $\C{b_S}3$ are at most 20 and 4. On any $t$ points the pair count in fives is at least $8\C t2-4$ by \eqref{eq:pair}. This gives 116 on each $S$ and 44 on $U$. Moving the negative term to the right would require
\[
 3(182+40+8)+2\cdot58+60+2\cdot4
 \ \ge\ 3\cdot232+98+88 ,
\]
that is, $874\ge882$. This completes Theorem~2. \hfill$\square$

\subsection{The seven smaller instances of the conjecture}\label{sec:seven}
For the remaining widths in Section~\ref{sec:comparison} we can now compare the proposed value in \cite[Conj.~9.1]{sadhu} with the unconditional bounds. The bound at 113 uses Section~\ref{sec:two}.
\begin{RDTable}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{lrrrrrrr}
\RDTableHead
Width $n$ &113&116&119&122&125&128&131\\\hline
$\mathrm{Rom}-1$ &562&572&582&592&602&612&622\\
Pair bound, rounded down &559&570&580&591&601&612&622\\
Upper bound here &558&569&579&590&600&611&621\\\hline
\end{tabular}
\end{RDTable}
The first five strict inequalities already follow from \cite[Thm.~1.3]{dgh}. At 128 equality in the pair bound fails. At 131 even its rounded value fails. For example $c=149$ at 131 gives $\mathrm{Rom}=623$, whereas $\Z(131)\le621$. These comparisons concern the stated version and make no claim of priority.

\newpage
\section{Four computer-assisted ceilings}\label{sec:finite}
Only the four entries in $U_{\rm comp}$ use this section. At each width a violation gives the following weight $E$ by thinning. Removing a column of size at most three would violate the preceding odd upper bound, including the auxiliary bound at 113. Thus $S=20$ forces sizes 4, 5 and 6 by \eqref{eq:slack}. Now
\[
 P=(326-n)/2-2m,\quad Q=n-P-m,\quad L=142-n-4m,\quad D=20-L .
\]
The following table separates the mathematical reductions checked in Lean from the ranges actually enumerated. Call a point with $h=3,d=0$ exceptional as before.
\begin{RDTable}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{rrclc}
\RDTableHead
$n$&$E$&Reduced $m$&Further restriction in the reduction&Tested $m$\\\hline
114&562&5, 6&No exception at 5, at most one at 6&2--7\\
116&569&4, 5&No exception at 4, at most one at 5&2--6\\
118&576&3--5&None needed&3--5\\
120&583&2--4&None needed&2--4\\\hline
\end{tabular}
\end{RDTable}
The first two reductions are \src{left114Duo} and \src{left116Fan}, the last two \src{range118} and \src{range120}. They quantify over all legal lists of the given length and weight. Our computations at 118 and 120 rely on the formally proved ranges. In particular exclusion of three sixes at 118 still requires computation.

\subsection{An exhaustive procedure}
The following slower description specifies the finite problem independently of the pruning used to run it. Label the $m$ six positions and $Q$ four positions. A row mask records the set of positions containing that point.

\textbf{1. Point types.} Generate every nondecreasing list of sixteen types $(h,f,d)$ with repetitions. Use $0\le h\le m$, $0\le f\le L$, $0\le d\le D$ and require the integers $q,p$ from \eqref{eq:local} to be in $[0,Q],[0,P]$. The coordinate totals must be $6m,3L,2D$. Sorting uses only row relabelling. A recursion may skip a type or take one copy and offer it again, reducing the remaining length and totals in the latter branch.

\textbf{2. Placing sixes and fours.} For each row try every pair of masks of weights $h,q$, retaining final column loads 6 and 4. Partial loads must be completable with the rows left. Intersections on pairs give $y,x$. Discard any triple already occurring more than twice. At full load this determines the fours and sixes, leaving only the fives. Neither identical rows nor identical column supports are excluded.

\subsection{Completing the leave and excluding the fives}
\textbf{3. Missing triples.} On each triple $t$ set $R_t$ to two minus its occurrences in fours and sixes. For each pair $ij$ let $v_{ij}=\sum_{t\supset ij}R_t=28-2x_{ij}-4y_{ij}$. A five containing the pair uses three of these slots. Thus the missing multiplicity on the pair must equal $v_{ij}\bmod3$ plus a nonnegative multiple of three.

Choose a pair with positive residue, or if there is none choose a point of positive remaining leave degree. Try every incident triple with positive residual capacity and three positive degrees. Decrease the three degrees and the triple capacity by one, updating all three pair sums. Recurse until all degrees and residues vanish, rejecting a branch that runs out of choices. Enumerate multisets, so a second copy can be chosen. Any solution must supply a next triple through the chosen pair or point. Induction on the remaining leave size proves coverage. At 114 and 116 no assignment passes this step.

\newpage
\textbf{4. Pricing fives.} After subtracting a candidate leave, write $R_t$ for the remaining capacities. An eligible five has all ten capacities positive. Find nonnegative integer prices $c_t$ and a positive threshold $b$ satisfying
\begin{equation}\label{eq:price}
 \sum_{t\subset F}c_t\ge b\quad\text{for every eligible five }F,
 \qquad \sum_t c_t R_t<Pb.
\end{equation}
These inequalities contradict the use of $P$ fives, even with repetitions. At 118 with five sixes we allow the larger capacities \emph{before} subtracting the leave and check every five eligible with those capacities. A price search can use linear programming with $b=1$, followed by clearing denominators. Only the integer inequalities count as a certificate. An unsuccessful price search would leave that branch open.

\subsection{Why the reductions in the enumeration preserve solutions}
\textbf{Labels.} At 114 and 116 minimize the row vector of pairs of integer masks lexicographically over label permutations within each size and row exchanges within equal types. Equal types have nondecreasing mask pairs. Within any class of labels with identical earlier rows, the next ones occupy the lowest bit indices, since swapping an earlier zero with a later one decreases the mask. These conditions hold on the same minimum. Equality must be allowed.

At 118 and 120 choose the six masks first. Within a type sort them and compare their sorted vector under all permutations of six labels preserving preceding sorted vectors. Keep a minimum and retain all tying permutations for the next comparison. Then for fours the row exchanges act only within equal types with the same six mask. The same minimum argument applies. A row need never be ordered against a row of different type.

\textbf{Pair tests.} For each pair keep possible intersections $(x,w,y,\ell)$ of row subsets of sizes $(q,p,h,f)$ in ground sets of sizes $(Q,P,m,L)$. Intersect the usual size bounds with \eqref{eq:pair} and the assigned bits. For each row, the neighbouring values of $(a,\ell,y,x)$ must sum to $(d,2f,5h,3q)$. Test coordinate ranges or accumulate reachable partial sums, discarding overdrafts. With $x,y$ fixed, the smallest possible $\ell$ also minimizes $a$. These tests only require consistency one row at a time.

Two additional tests in the six stage can be read directly from the counts. If $q=1$, its three partners have $x=1$, forcing an odd $a$ on each of those pairs, so $d\ge3$. At 118, $Q\le19$ and $r\le10$. Equation~\eqref{eq:moment} forces $r\le3$. At $r=3$ put $I=V/2$. Then $I+2C\le3$. The three inactive four masks have union size at least
\[
 (30+2I+C)-(6+3I)=24-I+C\ge21>Q ,
\]
by subtracting pair overlaps. Thus one may require $r\le2$ at 118. At 120 the corresponding test uses $r(21-r)\le3Q$.

For any subset of rows, balancing the loads over positions gives a lower bound for the sum of pair intersections. Moving a hit from a load $b$ to $c\le b-2$ decreases $\C b2+\C c2$. Apply this to fours, sixes and leave positions and sum \eqref{eq:pair}, bounding internal deficit by half the incident sum. Also $\sum_{j\ne i}\C{y_{ij}}3\le\C{h_i}3$, since three six positions through $i$ share at most one further point. Together with $a_{ij}\ge\lfloor 2y_{ij}/3\rfloor$, this bounds $\sum_{j\ne i}\C{y_{ij}}2$ by trying counts $y\ge2$ within the two budgets. The sum over $i$ must reach twice the balanced lower bound for pair meetings on pairs of six positions.

\textbf{Intersection tests.} Once sixes are placed, common four positions and common leave positions of three rows together fit the remaining capacity of that triple. For instance common fours on $i,j,k$ number at least $(x_{ik}+x_{jk}-q_k)_+$. They are bounded above by each pair intersection and by the remaining capacity. Sum the upper bounds over third rows to cover $2x_{ij}$, or $\ell_{ij}$ for leave positions. A union of four masks has size at least the sum of sizes less the sum of pair overlaps. Apply this also inside a fixed mask and its complement. All these tests admit weaker bounds when some bits remain unknown.

\newpage
\textbf{Partial leaves.} At a point $i$, mark $b$ required occurrences of incident leave pairs. At most $2f_i-b$ marks can lie in triples with no second mark. Two marks can share a triple only with distinct partners, available triple capacity and positive possible leave multiplicity on the partner pair. Try pairing a first mark with each allowed mate, or leaving it alone within the allowance, and recurse. A real leave supplies such a pairing. This test was used on small mark lists at 120. A separate check formed the graph of compatible marks and counted odd components after deleting subsets of vertices. Each odd component needs an unmatched mark or a distinct deleted partner.

The implementations use these necessary tests in different orders and may admit extra assignments. The final calculation starts again from the actual masks. Agreement of the number of indices processed would by itself say nothing about a branch lost inside an index.

\subsection{Results of the finite checks}
Here a profile is a multiset of sixteen point types. A mask record is a full assignment of sixes and fours surviving the chosen tests. The next column counts records admitting at least one leave. The last column counts the leave lists kept for pricing, including different lists on the same masks. The counts depend on traversal order and may include isomorphic records.
\begin{RDTable}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{rrrrrrr}
\RDTableHead
$n$&$m$&Profiles&After tests&Masks&Admit leave&Lists\\\hline
114&2--7&5\,852\,546&18\,549&141&0&0\\
116&2--6&10\,831\,842&20\,140&16&0&0\\\hline
118&3&643\,465&3\,880&1\,236&104&104\\
118&4&7\,291\,942&17\,336&119&0&0\\
118&5&3\,432\,502&3\,272&360&180&180\\\hline
120&2&13\,414&1\,027&8\,616&0&0\\
120&3&3\,008\,433&14\,942&1\,455&1\,323&1\,350\\
120&4&9\,936\,742&10\,519&99&99&99\\\hline
\end{tabular}
\end{RDTable}
All 1,733 price checks passed. In particular, 27 of the 1,323 records at $(120,3)$ admitted two leaves and both were tested. Each check tested all $\C{16}5=4368$ five-subsets for eligibility and then \eqref{eq:price}. In the order $(118,3),(118,5),(120,3),(120,4)$ the smallest positive differences $Pb-\sum_t c_tR_t$ were $12,4,2,6$ in the respective certificate units. Scaling is arbitrary. Thus all four target weights are excluded subject to the finite computations.

\section{Verification and scope}\label{sec:verify}
\textbf{Formal statements.} In Lean, \src{Z16.Mat} is a list of functions from \src{Fin 16} to \src{Bool}. The predicate \src{Good} bounds the sum of the products of three entries over the list by two for every ordered triple of distinct indices. The predicate \src{Exact} combines a universal upper bound with attainment at the same weight.

Theorem~1 is \src{Z16.exactFrom133} in \src{Boundary.lean}. It takes a natural number $n$ and the sole hypothesis $133\le n$. The code uses explicit lists for the shortened design. It checks their sizes and triple incidences directly. The projective-line description and the literature comparison are outside the formal statement. Theorem~2 and Theorem~1 together are \src{Z16.Reconcile.unconditional} in \src{Summary114.lean}, with variable upper endpoints instantiated by $562,569,576,583$. The upper bound in Theorem~2 also appears as \src{fullUpper} in \src{SummaryFront.lean}. The lower proofs for the orbit families use \src{GoodA}, \src{GoodB} and \src{GoodC}. They check explicit lists and take the indicated prefixes by size. The last three rows use \src{fromDesign}.

\newpage
At 133 the formal proof in \src{Residue.lean} finishes by summing an inequality over ordered pairs. Section~\ref{sec:boundary} gives a graph interpretation of the same shortage. The two interior equalities also have individual declarations \src{Z16.exact115} and \src{Z16.exact125} in \src{TwoWidths.lean}.

The declaration \src{Z16.Reconcile.supported} has \emph{four explicit hypotheses}. They assert the nonexistence of the restricted matrices in Section~\ref{sec:finite}. The four separate implications are \src{need114Duo}, \src{need116Fan}, \src{depends118} and \src{depends120}. Dropping a computation restores the corresponding $U$ in Table~\ref{tab:near}. None is used by \src{exactFrom133}. The only axioms reported for the summary declarations and \src{exactFrom133} are \src{propext}, \src{Classical.choice} and \src{Quot.sound}. An axiom report does not discharge arguments to a theorem.

\textbf{Reproduction.} The full companion includes \src{blocks.txt} with one width and its column masks per line, \src{table.csv}, and \src{check.py} for the two triple counts, small arithmetic tables and witness comparisons. In \src{lean/}, the 385 modules in \src{All.tsv} were checked with Lean 4.36.0-rc1 and its standard library. From a clean directory in that order, compile each module $M$ with \src{lean -j1 -s65536 -o M.olean M.lean}, then run \src{leanchecker -v M}. The printed definitions and types are in \src{Summary114.build.log}.

For the computational steps see \src{native/README.md}. The checks use C++20 with assertions enabled and Python 3.12. The file \src{native/Coverage.md} traces each hypothesis through the pruning rules and scheduled cases. The scripts \src{proofread.py} and \src{integral.py} check the saved records separately from the longer runs. A shared error in pruning could remove a feasible placement before pricing. Every ceiling using that test would then need to revert to $U$, even if all prices passed. The formal proof has no verified interface to these programs.

\textbf{Contributions and review.} Kenny Choi selected the problem and directed the investigation. An OpenAI Codex assistant (Astra) developed the arguments, constructions, programs and Lean proofs, drafted the text, searched the literature and performed internal checks. Two Codex assistants also explored widths 131 and 132. A further reader from the same model family saw the question and some hints before seeing the draft. The Codex assistant acting as research director knew the results, replayed 65 Lean modules for the unconditional claims and checked the saved layouts and prices separately. The internal review did not repeat the full enumeration. There has been no external peer review.

{\small\textcopyright\ 2027 Kenny Choi. Manuscript under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. See the companion for software terms.\par}


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{2pt}
\bibitem{culik} K. Čulík, \href{https://doi.org/10.4064/ap-3-1-165-168}{Teilweise Lösung eines verallgemeinerten Problems von K. Zarankiewicz}, \emph{Ann. Polon. Math.} \textbf{3} (1956), 165--168.
\bibitem{dgh} S. Davies, P. Gill and D. Horsley, \href{https://doi.org/10.1016/j.disc.2025.114924}{Improved upper bounds on Zarankiewicz numbers}, \emph{Discrete Math.} \textbf{349} (2026), 114924. Numbering from \href{https://arxiv.org/pdf/2411.18842v2}{arXiv:2411.18842v2}.
\bibitem{guy} R. K. Guy, \href{https://oeis.org/A001197/a001197.pdf}{A problem of Zarankiewicz}, Research Paper No.~12, Department of Mathematics, University of Calgary, January 1967.
\bibitem{inv} M. Kiermaier, V. Krčadinac and A. Wassermann, \href{https://doi.org/10.1007/s10623-026-01888-w}{Steiner 3-designs as extensions}, \emph{Des. Codes Cryptogr.} \textbf{94} (2026), 157.
\bibitem{km} E. S. Kramer and R. Mathon, \href{https://doi.org/10.1002/jcd.3180030606}{Proper $S(t,\mathcal K,v)$'s for $t\ge3$, $v\le16$, $|\mathcal K|>1$ and their extensions}, \emph{J. Combin. Des.} \textbf{3} (1995), 411--425.
\bibitem{roman} S. Roman, \href{https://doi.org/10.1016/0097-3165(75)90007-2}{A problem of Zarankiewicz}, \emph{J. Combin. Theory Ser. A} \textbf{18} (1975), 187--198.
\bibitem{sadhu} A. Sadhu, \href{https://arxiv.org/pdf/2608.07607v2}{A congruence obstruction to Roman's bound for Zarankiewicz numbers}, arXiv:2608.07607v2, 19 November 2026. Journal record \href{https://doi.org/10.1016/j.disc.2026.115552}{\emph{Discrete Math.} \textbf{350} (2027), 115552}.
\end{thebibliography}
\end{document}